\documentclass[11pt,oneside]{amsart}
\usepackage[a4paper,top=25mm,bottom=25mm,left=29mm,right=29mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Williams weights of positive lower density with congruences on the number of prime factors},pdfauthor={Daniele Cappello},pdfsubject={Number theory}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\pplus}{P^{+}}
\newcommand{\code}[1]{\texttt{\small\detokenize{#1}}}
\newcommand{\LL}{\operatorname{lcm}}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\G}{\mathrm{GRH}_{\mathrm D}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\title[Williams weights and factor counts]{Williams weights of positive lower density\\
with congruences on the number of prime factors}
\author{Daniele Cappello}
\dedicatory{UNICO/NOUS}
\date{January 1, 2027}
\begin{document}
\begin{abstract}
Let $\omega(n)$ count distinct prime factors. We give a Lean formalization
and an analytic proof of a positive lower density theorem for Williams
weights. There exists $c>0$ such that for every sufficiently large
integer $T$, at least $cT$ integers $a$ with $cT\le a<T$ and $(a,6)=1$
work simultaneously for every positive integer $d$ with
$d^{10041}\le a$. For each such $d$ there are more than
$2^{\lfloor a^{247/250}\rfloor}$ squarefree composite integers $n$ coprime to $a$
with $\omega(n)\ge a^{247/250}$, $\omega(n)\equiv1\pmod d$, and
$2p>a$, $p-a\mid n-a$, $p+a\mid n+a$ for every prime $p\mid n$.
The products may depend on $d$. The analytic argument uses the generalized
Riemann hypothesis for Dirichlet $L$-functions. The Lean proof imports
an external formal proof of this assertion, leaving no such hypothesis
in the final theorem. We count weights and impose no upper bound on $n$.
\end{abstract}
\maketitle

\section{Counting weights}

For a positive integer $a$, write $W_a(n)$ if $n>1$ is squarefree,
composite, different from $a$, and each prime $p\mid n$ satisfies
\begin{equation}\label{both}
              p-a\mid n-a,\qquad p+a\mid n+a .
\end{equation}
Divisibility is in $\Z$. This is the two-sign condition of
Echi~\cite{Ech} and Bouall\`egue, Echi and Pinch~\cite[Definition 0.3]{BEP}.
For example $231=3\cdot7\cdot11$ has weight $9$. The three differences
$-6,-2,2$ divide $222$, and the three sums $12,16,20$ divide $240$.
Here $(231,9)=3$. Coprimality with $a$ will be an extra conclusion.

We call $\omega(n)$, the number of distinct prime factors of $n$, its length.
Throughout, $\eta=247/250$. Write $\G$ for the assertion that for
every Dirichlet character of every positive modulus, all zeros of its
$L$-function with real part strictly between zero and one have real part
$1/2$. We specify this input in the statements so that the paper proof
can be read separately from the external formal development.

\begin{theorem}[Uniformity in the length modulus]\label{ta}
Assume $\G$. There exists $c>0$ such that for every sufficiently
large integer $T$ there is a set $\mathcal A_T$ of at least $cT$
integers $a$ with $cT\le a<T$ and $(a,6)=1$. For each $a\in\mathcal A_T$
and every positive integer $d$ with $d^{10041}\le a$ there is a finite
set $V_{a,d}$ of more than $2^{\lfloor a^\eta\rfloor}$ distinct integers.
Every $n\in V_{a,d}$ satisfies
\[
  W_a(n),\qquad (n,a)=1,\qquad
  \omega(n)\ge a^\eta,\qquad \omega(n)\equiv 1\pmod d,
\]
and $2p>a$ for every prime $p\mid n$.
\end{theorem}

The order of choices matters. One set of weights works for all the
permitted moduli. The set of products is chosen after the modulus.
No assertion of disjointness between these sets is needed.
We do not optimize the constants $247/250$ and $10041$.

\begin{corollary}[Odd length]\label{odd}
Assume $\G$. A set of weights $a$ coprime to $6$ has positive lower
density among all positive integers and the following property.
For each such $a$, more than $2^{\lfloor a^\eta\rfloor}$ distinct integers
$n$ satisfy $W_a(n)$, $(n,a)=1$, $\omega(n)\ge a^\eta$ with $\omega(n)$
odd, and $2p>a$ for every prime $p\mid n$.
\end{corollary}
\begin{proof}
For large enough $T$, $cT\ge 2^{10041}$. Take $d=2$ throughout
$\mathcal A_T$ and divide the number of qualifying weights up to $T$
by $T$. The resulting lower bound $c$ holds for every sufficiently
large $T$.
\end{proof}
For an odd modulus $d$, the congruence alone does not force odd length.
If both conditions are wanted one may use $\LL(2,d)$ when it is in range.

\subsection*{Relation to the earlier count}
Corollary~2 of \cite{Cap} gives the odd-length multiplicity for a set
of weights of density one under $\G$, with a stronger divisibility
condition. Its intersection with the integers coprime to $6$ has
density $1/3$. Thus the odd-length lower-density conclusion already
follows from that paper under its stated input. The focus here is the
simultaneous range of moduli in Theorem~\ref{ta} and a formal derivation
that supplies the analytic input. The parity coordinate of
\cite[Section~4]{Cap} is a special case of the cyclic coordinate here.
The method uses a single smooth shift,
a choice of compatible signs, and a cyclic coordinate for the length.
We neither improve the density-one statement nor claim a first
counterexample to \cite[Conjecture 2.7(2)]{BEP}. That conjecture would
require every admissible weight to be divisible by $3$.

Shunia~\cite{Sh} studies the fixed weight $1$. We use ideas from the
character and auxiliary-prime methods in this line of work, without
using its existence theorem. Mele~\cite{Mele} prescribes the exact
number of factors under a single shifted divisibility condition,
with hypotheses on the shifts and the supply of primes.
In \eqref{both} the two signs must hold for the same product.
Theorem~\ref{ta} gives no conclusion for any preassigned weight.

\subsection*{Proof strategy and status}
To see where the modulus enters, suppose that a pool of primes has
already been put in one class $c_0$ modulo a small integer $C_0$,
with $(c_0,C_0)=1$. A product of $s$ such primes has residue
$c_0^s$. Requiring $s\equiv1\bmod d\varphi(C_0)$ enforces both the
desired length and the residue $c_0$. The main issue is to find
enough products while paying for the extra characters of this cyclic
group. Spacing of the primes bounds $C_0$, and the choice of auxiliary
primes controls exceptional characters before the final modulus is known.

In the formal development, \code{Close435.lean} obtains $\G$ from
\code{LFunction_eq_zero_re} in the compact external proof~\cite{GRH}.
There is no free $\G$ argument in either final Lean declaration.
This use of the theorem differs from proving the result by a method
that avoids $\G$. The verification record in~\cite{AVS} concerns
the external dependency. Section~\ref{formal} describes the separate
checks and the differences between the analytic and formal arguments.
All logarithms are natural unless a base is indicated.

\section{One shift at a time}\label{analytic}
Write $\pplus(k)$ for the largest prime divisor of $|k|>1$,
with $\pplus(\pm1)=1$. A nonzero integer $k$ is $z$-smooth if
$\pplus(k)\le z$. We use the prime number theorem, partial summation,
the Brun--Titchmarsh inequality~\cite{BT} and standard facts about
Dirichlet characters~\cite{DLMF}. We assume $\G$ throughout the
analytic argument. The same smoothed prime sum is useful twice,
first at small moduli in a counting problem and later at very large
conductors in a character estimate. The single power of the logarithm
of the modulus is important in the second use.
\begin{lemma}[Weighted prime sums]\label{char}
Assume $\G$. Fix $1/2<\sigma<1$. For any nonprincipal Dirichlet
character $\chi$ modulo $m$ and $x\ge2$,
\begin{equation}\label{D}
 \left|\sum_{j\le x}\Lambda(j)\chi(j)\log(x/j)\right|
 \ll_\sigma x^\sigma\log(2m).
\end{equation}
The same bound holds with the sum restricted to primes.
\end{lemma}
\begin{proof}
For $\Re z>0$, partial summation and the bound $m$ for the partial sums
of a nonprincipal character give $|L(z,\chi)|\le m|z|/\Re z$.
In $1/2<\Re z<1$ there are no zeros by $\G$. On $\Re z=1$ we
use the classical nonvanishing theorem~\cite{NV}. To the right
we use the Euler product. This includes
imprimitive characters. The omitted Euler factors have zeros only on
the imaginary axis. Choose the analytic logarithm matching the Euler
series on $\Re z>1$. Its value at $2+it$ is bounded absolutely.
Put $\delta=\sigma-1/2$. In the disc of centre $2+it$ and radius
$3/2-\delta/4$ its real part is at most
$O(\log(2m(4+|t|)))$. The Borel--Carath\'eodory inequality on the
concentric disc of radius $3/2-\delta/2$, then Cauchy's derivative
estimate, give
\[
 |L'/L(u+it,\chi)|\ll_\sigma \log(2m(4+|t|))
 \qquad(\sigma\le u\le2).
\]
On the line $\Re z=2$, integrate $-(L'/L)(z,\chi)x^z/z^2$
against $dz/(2\pi i)$. Termwise integration is absolutely justified.
The integral of $u^z/z^2$ with the same normalization is
$(\log u)_+$, by closing to the left for $u>1$ and to the right for
$u<1$, with continuity at one. Thus we get the sum on the left of
\eqref{D} before taking its modulus. Move the line to $\sigma$.
No pole is crossed. The horizontal sides at heights $\pm V$ contribute
$O_\sigma(x^2\log(2m(4+V))/V^2)$. The remaining integral satisfies
\eqref{D} since $(1+\log(4+|t|))/(\sigma^2+t^2)$ is integrable.
Finally the proper prime powers contribute at most
$O(\sqrt x\log^3(2x))$, by summing $x^{1/j}$ for
$2\le j\le\log_2 x$. This is absorbed for fixed $\sigma>1/2$.
\end{proof}
\subsection*{A common probability law}
For primes $Y<p\le2Y$ use the weight
\[
 w_Y(p)=\frac{\log p}{\log(2Y)}
 \max\left(0,\min\left(1,
 \frac{\min\{\log(4p/(5Y)),\log(3Y/(2p))\}}{\log(201/200)}\right)\right).
\]
Put $S_Y=\sum_p w_Y(p)$. Use the probability law $w_Y(p)/S_Y$
and denote expectation by $\mathbb E_Y$. The weight lies in $[0,1]$.
Its second factor equals one for $201Y/160\le p\le100Y/67$.
Since $100/67-201/160>0.235$, the prime number theorem gives
$S_Y\ge0.23Y/\log Y$ for all sufficiently large $Y$.

\subsection*{Distribution and the cost of the middle primes}
For $\lambda=\log(201/200)$ the quantity $\lambda\log(2Y)w_Y(p)$ is $\log p$ times the combination
of $(\log(x/p))_+$ at
\[
 x=3Y/2,\quad100Y/67,\quad201Y/160,\quad5Y/4
 \qquad\text{with signs }+,-,-,+.
\]
Indeed the two sloping pieces have logarithmic width $\lambda$.
This combination vanishes off the support. Hence for every nonprincipal $\chi$ modulo $m$, with no bound on $m$, Lemma~\ref{char} gives
\begin{equation}\label{law}
 |\mathbb E_Y\chi(p)|\ll_\sigma Y^{\sigma-1}\log(2m).
\end{equation}
For $m\le Y$ and a reduced residue class $b\bmod m$, orthogonality gives
\begin{equation}\label{classlaw}
 \Pr_Y(p\equiv b\pmod m)=1/\varphi(m)+O_\sigma(Y^{\sigma-1}\log(2m)).
\end{equation}
The principal term is exact since $p>Y$. Averaging the other characters
costs no factor $\varphi(m)$.

\begin{proposition}[A uniform supply, assuming $\G$]\label{win}
For all sufficiently large $Y$ and every integer $0<|v|\le Y$,
at least $Y/(1000\log Y)$ primes $p\in(Y,2Y]$ have $p-v$
$Y^{12/25}$-smooth.
\end{proposition}
\begin{proof}
Write $F(p)=p-v$. For sufficiently large $Y$ we have
$0<F(p)\le Y^{1.001}$. For prime divisors counted once put
\[
 t_\ell=\frac{\log\ell}{\log Y},\qquad
 A_p=\sum_{\substack{\ell\mid F(p)\\t_\ell\le0.48}}t_\ell,\qquad
 B_p=\sum_{\substack{\ell\mid F(p)\\t_\ell>0.48}}(0.56-t_\ell)_+.
\]
For $\ell\nmid v$, divisibility is one unit class modulo $\ell$.
Use \eqref{classlaw} with $\sigma=0.51$, and retain only those $\ell$ for
the lower bound. The total error is $O(Y^{-0.01}\log Y)$. By partial
summation, $\sum_{\ell\le z}(\log\ell)/\ell\sim\log z$ over primes.
The excluded sum for $\ell\mid v$, before normalization, is
$O(1+\log\log Y)$. Split at $\log Y$, using
$\sum_{\ell\mid v}\log\ell\le\log|v|$ above that point.
As $1/(\ell-1)\ge1/\ell$, this yields
\[
 \mathbb E_Y A_p\ge\sum_{\substack{\ell\le Y^{0.48}\\\ell\nmid v}}
 \frac{t_\ell}{\ell}-O(Y^{-0.01}\log Y)\ge0.479
\]
eventually.

For $0.48<t_\ell\le0.56$ the primes dividing $v$ contribute nothing.
If $\ell$ divided both $v$ and $p-v$, it would divide the prime $p$,
which is impossible since $\ell<p$. On the support of $w_Y$, the interval
length is $Y/4$. The Brun--Titchmarsh bound for a unit class
\cite[Theorem 2, (1.10), p.~121]{BT} is at most
\[
 \frac{2.06(Y/4)}{\ell\log(Y/(4\ell))}
 \ \le\ \frac{103}{49}\frac{Y}{\log Y}\frac{t_\ell}{\ell}
\]
for large $Y$. The endpoints can be real. We used $2\ell/(\ell-1)\le2.06$
for $\ell\ge35$ and $t_\ell(1-t_\ell-\log_Y4)>0.245$, uniformly in
the band once $\log_Y4\le0.001$.

Split this range into eight bands of width $0.01$ in $t_\ell$.
On each, $\sum t_\ell/\ell\le0.0103$ eventually by the preceding
prime sum. Since $w_Y\le1$, we obtain
\[
 S_Y\mathbb E_Y B_p
 \le\frac{103}{49}\cdot0.0103
       \sum_{j=1}^8\frac j{100}\frac{Y}{\log Y}
 <0.0078\frac{Y}{\log Y}<0.035S_Y .
\]
For a bad prime choose a divisor with $t_\ell>0.48$. Then
$A_p\le1.001-t_\ell\le0.441+B_p$. For every prime in the window, $A_p\le1.001$.
If $N_{\rm good}$ counts the good primes, then
\[
  0.479S_Y\le(0.441+0.035)S_Y+0.560N_{\rm good}.
\]
Thus $N_{\rm good}\ge3S_Y/560\ge Y/(1000\log Y)$.
\end{proof}

\subsection*{Fixing the exceptional characters before choosing the modulus}
Here and below $\mathcal P$ is any set of $H\ge1$ primes in $(Y,2Y]$.
For $D\ge2$ let $\mathcal E$ consist of primitive nonprincipal characters
$\chi$ of conductor $f\le D$ with
$|\sum_{p\in\mathcal P}\chi(p)|\ge H/3$.
\begin{lemma}\label{cap}
For fixed $1/2<\sigma<1$, if
$Y^\sigma\log(2D)=o(H)$ along our parameters, then
$|\mathcal E|\ll Y/H$. This estimate is uniform in $\mathcal P$.
\end{lemma}
\begin{proof}
If the list is empty we are done. Otherwise set $J=|\mathcal E|$ and multiply each character by a phase
$z_\chi$ aligning its sum with the positive real axis.
Cauchy--Schwarz gives
\[
 J^2H/9\le\sum_{p\in\mathcal P}\left|\sum_\chi z_\chi\chi(p)\right|^2
 \le\sum_{p\le4Y}
 \frac{\log p\log(4Y/p)}{\log Y\log2}
 \left|\sum_\chi z_\chi\chi(p)\right|^2 .
\]
All character sums in this display run over $\mathcal E$.
The weight dominates one on $\mathcal P$. Each diagonal term is
$O(Y)$, even on summing over integers instead of primes, by
$\sum_{j\le x}\log(x/j)\le x$. For distinct primitive characters the
product with the conjugate, lifted to the product modulus, is
nonprincipal by uniqueness of the inducing primitive character.
Lemma~\ref{char} bounds each off-diagonal term by
$O_\sigma(Y^\sigma\log(2D))$. Absorb their total in the left side.
\end{proof}
\noindent This is a bound on a list made \emph{before} sampling. It does
not require cancellation on an arbitrary thin set of primes. The
principal character is not an exception in this convention.

\section{From one smooth shift to many weights}
We give the counting argument explicitly. It is the point at which
varying the weight makes the two signs accessible.

\begin{lemma}\label{shifts}
For every sufficiently large $Y$ there is a set $V$ of at least
$Y/172800$ distinct positive multiples $v$ of $3$, with $4v\le Y$ and
$\pplus(2v)\le Y^{12/25}$.
\end{lemma}
\begin{proof}
Put $u=\floor{Y^{1/20}}$, so $u^{20}\le Y\le u^{21}$ for large $u$.
Take
\[
 v=3ijh,\quad u^7<i\le u^8<j\le u^9,\quad
 1\le h\le\floor{Y/(12ij)},
\]
where $i,j$ are prime. Then $h\le u^6$. Unique factorization recovers
$i,j$ from their disjoint bands, and hence $h$. All prime factors of $2v$
are at most $u^9\le Y^{9/20}$. Since $ij\le u^{17}$, the floor is at
least $Y/(24ij)$ for large $u$.
By partial summation and the prime number theorem the two sums of
reciprocals tend to $\log(8/7)$ and $\log(9/8)$, respectively.
They exceed $1/80$ and $1/90$ for large $u$.
Summation gives the stated bound.
\end{proof}

\begin{proposition}[Using $\G$]\label{dense}
For every sufficiently large $Y$,
at least $Y/(2\cdot10^9)$ distinct integers $a$ with $Y/2<a<2Y$ and $(a,6)=1$ satisfy
\[
  \#\{Y<p\le2Y:\ p\text{ prime},\ p>a,\
     \pplus((p-a)(p+a))\le Y^{12/25}\}\ge Y^{124/125}.
\]
\end{proposition}
\begin{proof}
Pair each $v\in V$ from Lemma~\ref{shifts} with all the primes supplied
by Proposition~\ref{win}. There are at least $Y^2/(172800000\log Y)$ pairs.
Set $a=p-2v$. Then $a$ lies in the claimed interval, is odd and is
nonzero modulo $3$. The identities
\[
           p-a=2v,\qquad p+a=2(p-v)
\]
give both smoothness conditions. Within a fixed weight the map to $p$
is injective since $v=(p-a)/2$.

Put $L_*=\floor{Y^{124/125}}$. Fibres of size at most $L_*$ account for
at most $2YL_*$ pairs. Each remaining fibre has size at most $4Y/\log Y$
by the prime number theorem. If there are $H$
remaining fibres then, since $Y^{-1/125}\log Y\to0$, eventually
\[
 \frac{Y^2}{172800000\log Y}
 \le 2YL_*+H\frac{4Y}{\log Y}
 \le \frac{2Y^2}{10^9\log Y}+H\frac{4Y}{\log Y}.
\]
This implies the claimed lower bound for $H$.
\end{proof}

\begin{lemma}[Separating signs]\label{signs}
Let $R$ be a sufficiently large integer, $Y\le R^{10040}$, and
$a$ a positive odd integer. Given at least $R^{9952}$ odd primes
$a<p\le2Y$, one can retain at least $R^{9940}$ of them with
$\gcd(\LL_p(p-a),\LL_p(p+a))=2$ on the retained set.
\end{lemma}
\begin{proof}
For each such $p$ we have $\gcd(p-a,p+a)=2$. Keep a class of $p$
modulo four containing at least half the primes. One of the two signs
now has valuation one at 2 throughout. Give each odd prime dividing a
shift a fair independent sign. Keep $p$ if every odd prime divisor of
$p-a$ has the minus sign and every odd prime divisor of $p+a$ has the
plus sign. These requirements are disjoint for each $p$.
Put $\nu=\max_p(\omega(p-a)+\omega(p+a))$. The expected number left is
at least $R^{9952}/2^{\nu+1}$, so some colouring retains at least this
many. No odd prime divides both lcms.

For fixed $C\ge2$ and $t\ge1$ we have $C^{\omega(t)}\le C^C t$. At most $C$ prime divisors are below $C$ and the others pay for themselves.
With $C=2^{3000}$ and $t\le4Y\le R^{10042}$, this gives
$2^{\omega(t)}\le R^{1+10042/3000}$ eventually. Hence
$2^{\nu+1}\le R^{12}$, as required.
\end{proof}

\section{Selecting products with two signs}
We prove the following form of \code{signed_many}. The intermediate
scales below are chosen for the paper proof.

\begin{proposition}[Signed selection, using $\G$]\label{signed}
Let $R$ be a sufficiently large integer, $R^{10000}\le Y\le R^{10040}$,
and $a$ a positive odd integer. Suppose that at least $R^{9952}$ primes $p\in(Y,2Y]$ satisfy
$p>a$ and $\pplus((p-a)(p+a))\le R^{4820}$. For every integer $1\le d\le R$
there is a set of more than $2^{R^{9928}}$ distinct $W_a$-numbers $n$
coprime to $a$ with
\[
 \omega(n)\ge R^{9929},\quad d\mid\omega(n)-1,\quad
          p>Y\text{ for every prime }p\mid n.
\]
\end{proposition}

\subsection*{The common counting mechanism}
For independent decisions of probabilities $r_i$ on elements $g_i$ of
a finite abelian group $G$ (written multiplicatively), character
orthogonality expresses the probability of hitting $w$ as
\[
  |G|^{-1}\sum_{\chi}\overline{\chi(w)}
     \prod_i(1-r_i+r_i\chi(g_i)).
\]
Indeed, expand the product and apply the character sum to each subset.
Each factor has modulus at most one. For $|z|=1$ the squared modulus
of $1-r+rz$ equals $1-2r(1-r)(1-\Re z)$. Thus, on a block $J$ with
constant rate $\rho$, a character with
$\sum_{i\in J}\Re\chi(g_i)\le |J|/2$ contributes at most
$\exp(-\rho(1-\rho)|J|/2)$ in the sum before division by $|G|$.
For the few characters on which this estimate is unavailable,
we will use auxiliary primes.

\begin{proof}[Proof of Proposition~\ref{signed}]
By Lemma~\ref{signs}, retain at least $R^{9940}$ primes for which there is
one integer $b$ satisfying $p-a\mid b-a$ and $p+a\mid b+a$.
Indeed, for $M_\pm=\LL_p(p\pm a)$ the two classes modulo $M_-$ and
$M_+$ are compatible precisely when $(M_-,M_+)\mid2a$, by CRT.
The extraction gives gcd two. Put $B(x)=\LL(x-a,x+a)$ for $x>a$. Then $B(p)\mid b-p$.

\smallskip\noindent\textit{Step 1. The small component.}
Group the retained primes by the four valuations
$e_\ell=v_\ell(B(p))$ at $\ell\mid210$ and their classes modulo
$\ell^{e_\ell+1}$. Each valuation has $O(\log Y)$ possibilities.
When positive, the class modulo $\ell^{e_\ell}$ is either $a$ or $-a$,
since the valuation is the maximum of the two shift valuations.
There are at most $2\ell$ lifts, including the case $e_\ell=0$.
A largest class $\mathcal P$ has size $H\gg R^{9940}/(\log Y)^4$, so
$H\ge R^{9930}$ eventually.
Let $C_0=\prod_{\ell\mid210}\ell^{e_\ell}$, $C=210C_0$ and let $c$
be a common representative modulo $C$. Every $x>a$ in this class
has exactly the prescribed four valuations. Divisibility through
exponent $e_\ell+1$ is unchanged. We have $b\equiv c\bmod C_0$, and $c$ is
a unit modulo $C$ because each $p$ exceeds 7. Spacing gives
$(H-1)C\le Y$. Since $H-1\ge R^{9930}/2$, the length modulus satisfies
\[
 h:=d\varphi(C_0)\le RC\le RY/(H-1)\le 2R^{111}.
\]
A length congruent to one modulo $h$ is one modulo $d$ and forces
the product of primes in this class to be $c\bmod C_0$.

Let $A$ be the lcm of $B(p)/C_0$ over this class. Then $(A,210)=1$,
$\log A\le R^{4820}\log(4Y)$ by bounding every maximal prime power
by $4Y$, and $(b,A)=1$ since $b\equiv p\bmod B(p)$ and
$p\nmid 2a$ for these odd primes. Take
\[
  Z=\left\lceil e^{R^{4840}}\right\rceil,\quad
  D=e^{R^{4860}},\quad T_0=\lfloor(\log Y)^4\rfloor,\quad
  m=CA\prod_{\substack{t\le T_0\\ t\ {\rm prime},\ t\nmid CA}} t .
\]
Thus $\log m=o(\log Z)$. With $\sigma=0.501$ we have
$Y^\sigma\log(2D)\ll R^{9890.04}=o(H)$. Apply Lemma~\ref{cap} and
retain from its list only conductors prime to $210$.

\noindent\textit{Step 2. A random auxiliary prime.}
Write $f$ for a conductor on this list. Omit those $f\mid m$ with
$f\nmid A$. Each contains an added prime that we shall exclude
from the final modulus. Denote the remaining list by $E$.

Prescribe a unit class $u$ modulo $m$ as follows. Use $c$ on $C$.
On each exact prime power of $A$ choose a uniform unit avoiding
$\pm a$ modulo the underlying prime, independently across components.
At each added prime fix any such unit. There are enough choices since
all these primes are at least $11$. Given $u$, choose a prime $q$
according to the law $w_Z/S_Z$ of Section~\ref{analytic} restricted to the class
$u$ and renormalized there. Thus $Z<q\le2Z$ and
\[
 B(q)=C_0 U(q), \qquad (U(q),m)=1.
\]
Indeed the small valuations are fixed and every other prime of $m$
has been avoided. Since $m=Z^{o(1)}$, we have $m\le Z$ eventually. By
\eqref{classlaw} with $\sigma=3/5$, uniformly in \emph{reduced}
residue classes $u\bmod m$, the mass before conditioning is
\[
 \Pr_Z(q\equiv u\bmod m)=
 \frac{1+O(\varphi(m)Z^{-2/5}\log(2m))}{\varphi(m)}
 =\frac{1+o(1)}{\varphi(m)} .
\]
This is positive. Nonunit classes have zero mass and are never drawn.

For $\chi\in E$ with $f\nmid m$, expand the class indicator into
characters $\psi\bmod m$. Each product $\chi\bar\psi$ on modulus $fm$
is nonprincipal, for otherwise the inducing primitive conductors agree.
The expansion is valid even when $q\mid f$, since $q$ is a unit modulo
$m$ and the character is zero at such $q$. Averaging over $\psi$
and then dividing by the class probability gives
\[
  |\mathbb E(\chi(q)\mid u)|
      \ll m Z^{-2/5}\log(2mD)=o(1).
\]
There is no factor $\varphi(f)$ in this estimate.

If $f\mid A$, the value depends only on the chosen residue.
Some component on an exact power of a prime $\ell\mid A$ is nontrivial.
The complete sum there is zero. Removing at most two of $\ell-1$
equal fibres leaves an average of modulus at most $2/(\ell-3)\le1/4$.
The remaining averages have modulus at most one. Thus in either case
$|\mathbb E\chi(q)|\le1/4$ for large $R$, after averaging over $u$.
For every $h$-th root $\zeta$ define $F_{\chi,\zeta}(q)=
|(1+\zeta\chi(q))/2|$. Cauchy--Schwarz gives
\[
   \mathbb E F_{\chi,\zeta}(q)\le\sqrt{5/8}<4/5.
\]
Before sampling, choose the least positive integer $k$ with
$h(|E|+1)(4/5)^k\le1/16$. By Lemma~\ref{cap} and the bound on $h$,
$k=O(\log Y)$. Repeat the entire draw independently $k$ times,
including a fresh choice of $u$ at each step. Then
\[
 \mathbb E\sum_{\chi\in E}\sum_{\zeta^h=1}
                \prod_{i=1}^k F_{\chi,\zeta}(q_i)\le 1/16 .
\]
The index set and the cost function are fixed before sampling. The
realized cost is random. The estimate uses no conditioning on whether
a conductor divides the eventual modulus.

For example, modulo 13 with $a=1$, deleting $\pm1$ leaves four
quadratic residues and six nonresidues. For the quadratic character
and phase one, each factor $F$ is either zero or one. Reusing the
same uniformly chosen allowed class in all draws gives expectation $4/10$ for the product,
whereas fresh classes give $(4/10)^k$. Here the local character mean
is $-1/5$, so the bound $2/(13-3)$ for its modulus is attained.
This example does not assert exceptionality.

\noindent\textit{Step 3. Excluding collisions in the product measure.}
For a prime $t\nmid m$ with $T_0<t\le Z^{1/8}$ we have
$mt\le Z$ and $mt Z^{-2/5}\log(2mt)=o(1)$ uniformly.
In a fixed allowed class $u$, the event $t\mid B(q)$ requires one of
at most two unit residues modulo $t$, since $q>Z>t$. By CRT and
\eqref{classlaw} at $mt$ and at $m$, respectively,
\[
 \Pr\bigl(t\mid B(q)\;\big|\;u\bigr)
 \le \frac{2(1+o(1))/\varphi(mt)}{(1+o(1))/\varphi(m)}
 =\frac{2+o(1)}{t-1}.
\]
This bound survives averaging over $u$.
Independence of two draws now gives total probability $O(1/T_0)$ for
a shared divisor in this range, by summing the squares. Conditioning
the second draw on the absence of earlier collisions would not justify
this calculation.

Given $q_i$, at most $16$ distinct primes $t>Z^{1/8}$ divide $U(q_i)$
for large $Z$, since $B(q_i)<4Z^2$ and $Z^{17/8}>4Z^2$.
For any such prime and any class $u$ of a new draw, at most
$2(Z/(mt)+1)$ integers in the window meet the two possible congruences.
Each prime in this class has conditional mass $O(m\log Z/Z)$, by the
lower bound on $S_Z$ and the class mass. Thus the probability for
each $t$ is $O((Z^{-1/8}+m/Z)\log Z)$.
The same reasoning with $t=q_i$ bounds the event $q_i\mid B(q_j)$.
Equality $q_i=q_j$ costs at most $O(m\log Z/Z)$.

A union bound over ordered pairs costs $o(1)$ since $k^2/T_0=o(1)$.
By Markov the chance of cost above $1/4$ is at most $1/4$.
Hence there is a choice without any collision and with
the sum of Step 2 at most $1/4$. Fix this choice, write $U_i=U(q_i)$ and set
\[
  L=A\prod_i U_i,\qquad
  \log L\le R^{4820}\log(4Y)+k\log(4Z^2)<\log D.
\]
We have $(C_0,L)=1$, $(L,m)=A$ and the external components $A,U_i$
are pairwise coprime. Every $q_i$ is a unit modulo $L$. It avoids $m$,
its own shifts because $q_i>a$, and the other shifts by construction.
Remove from $\mathcal P$ the primes dividing $L$. This deletes at most
$\log L/\log Y=o(H)$ elements. Let $\mathcal P'$ be the remainder and
$H'=|\mathcal P'|$. No recomputation of $A$ is needed.

\smallskip\noindent\textit{Step 4. The target.}
Use the group
\[
  G=(\Z/h\Z)\times(\Z/L\Z)^\times .
\]
The first coordinate is additive and the second is multiplicative.
Each prime $x$ in $\mathcal P'$ or among the $q_i$ gives $(1,x\bmod L)$.
Take the target $(1,w)$, where CRT gives a unit $w$ with $w=b\bmod A$ and $w=q_i\bmod U_i$.
A hit with product $n$ gives $n\equiv c\bmod C_0$, since every input is
$c\bmod C_0$ and the length is one modulo $h$. For an initial prime $p$,
$B(p)/C_0$ divides $A$, and $b\equiv p\bmod B(p)$.
For an auxiliary prime we have $B(q_i)=C_0U_i$. Thus $n\equiv x\bmod B(x)$
for every selected prime $x$, exactly what both signs require.

\noindent\textit{Step 5. Counting hits.}
Include each prime independently with probability $1/2$.
A character is specified by a phase $\zeta^h=1$ and a character of the
unit group modulo $L$. The latter has a unique primitive representative
of conductor $f\mid L$. On our inputs their values agree. Normalize the
hit probability by multiplying by $|G|$. The trivial term is one by
orthogonality. We bound all other terms in absolute value.

\begin{itemize}
\item For a nonprincipal external character exceptional in the sense
of Lemma~\ref{cap}, the conductor is prime to $210$, is at most $D$
and, if it divides $m$, divides $A$ since $(L,m)=A$.
Thus its representative was included in $E$. Each representative induces
at most one character at level $L$. Dropping initial factors of modulus
at most one, the total cost for these terms is at most $1/4$.
\item Otherwise a nonprincipal external character has sum over
$\mathcal P'$ of modulus at most $H/3+H-H'\le H'/2$, using its
primitive representative on the original set. Rotation by $\zeta$
does not change that bound. Since $|(1+z)/2|\le
\exp(-(1-\Re z)/4)$ for $|z|=1$, the total cost is at most
$|G|\exp(-H'/8)=o(1)$.
\item With principal external character and $\zeta\ne1$, the cost is
at most $h\exp(-H'/(8h^2))=o(1)$. Some power $\zeta^j$ with $j<h$
has nonpositive real part by the geometric sum, so
$1\le|1-\zeta^j|\le h|1-\zeta|$. Use
$|(1+\zeta)/2|^2=1-|1-\zeta|^2/4$.
\end{itemize}
Since $\log|G|\le\log h+\log D$ and $H'\ge R^{9930}/2$ for large $R$,
the hit probability is at least $1/(2|G|)$. If $S$ denotes the
number of chosen initial primes, Markov applied to $2^{-S}$ gives
 $\Pr(S<H'/4)\le[2^{1/4}(3/4)]^{H'}=o(1/|G|)$.
There are therefore at least $2^{H'+k}/(3|G|)>2^{R^{9928}}$
subsets hitting the target with at least $H'/4\ge R^{9929}$
prime factors. Their products are distinct by unique factorization,
squarefree, composite and coprime to $a$ since all factors exceed $a$.
The target gives both signs and the required length congruence.
Since $h\le 2R^{111}$ and $|\mathcal E|\ll Y/H$, the error bounds
are uniform for $1\le d\le R$. The draws may be repeated separately
for different $d$.
\end{proof}

\section{The common set of weights}

\begin{proof}[Proof of Theorem~\ref{ta}]
Put $Y=\lfloor T/2\rfloor$. For large $T$ we have $T/4\le Y\le T/2$.
Take for $\mathcal A_T$ the weights in Proposition~\ref{dense}.
There are at least $T/(8\cdot10^9)$ of them, all in $(T/8,T)$.
For the paper proof we can take $c=1/(8\cdot10^9)$.

Choose $R=\lceil Y^{1/10040}\rceil$. For large $R$,
$Y>(R-1)^{10040}\ge R^{10033}$. It follows that
\[
 R^{10000}\le Y\le R^{10040},\quad
 Y^{124/125}\ge R^{9952},\quad Y^{12/25}\le R^{4820},
\]
since $10033\cdot124/125>9952$ and $10040\cdot12/25=4819.2$.
All the hypotheses on the initial pool in Proposition~\ref{signed}
hold for each of the chosen weights.

Now fix any such $a$. From $a<2Y\le R^{10041}$, every positive
integer $d$ with $d^{10041}\le a$ satisfies $d\le R$.
Apply Proposition~\ref{signed} separately for each $d$.
As $10041\eta=9920.508<9928$, we have
\[
  \lfloor a^\eta\rfloor\le R^{9928},
  \qquad a^\eta\le R^{9929}.
\]
Thus both the number of products and the number of prime factors
have the required lower bounds. Each prime factor exceeds $Y>a/2$.
The selection of $\mathcal A_T$ preceded the choice of $d$.
\end{proof}

\section{Formal statements and dependencies}\label{formal}

The formal proof uses Lean 4.35.0, Mathlib at revision
\texttt{56a00585}, and the \code{grh-compact} project of
\cite{GRH}. The two final declarations live in the namespace
\code{Korselt.Williams.Param}. The following guide separates the
claims that can be read from the statements from the choices made
in the exposition.

\begin{center}
\small
\begin{tabular}{@{}p{.37\linewidth}p{.57\linewidth}@{}}
\toprule
Source and declaration & Role in the argument\\
\midrule
\code{Close435.lean} \newline \code{Korselt.Candidate.dirichlet}
 & Supplies the assertion on Dirichlet zeros used by the local analytic
 estimates, via the external module \code{Main}.\\[4pt]
\code{Check.lean} \newline \code{simultaneous_bounded}
 & A common scale in $[U,KU]$ for all shifts in the stated range,
 for every large $U$, with one fixed $K$.\\[4pt]
\code{DensityWeights.lean} \newline \code{dense_windows}
 & Converts these scales into families of weights with many primes
 having both shifts smooth.\\[4pt]
\code{Strengthening.lean} \newline \code{signed_many}
 & Counts the distinct products and controls the residue of their
 length, uniformly for $1\le d\le R$.\\[4pt]
\code{StrengthTransfer.lean} \newline \code{rich_density}
 & Theorem~\ref{ta}, with the conditions on $d$ and the products
 inside the definition \code{rich}.\\[4pt]
\code{Quantified.lean} \newline \code{many_odd_density}
 & Corollary~\ref{odd}, with the two divisibilities and odd factor
 count written out in the statement.\\
\bottomrule
\end{tabular}
\end{center}

In the formal proof, \code{rich_density} chooses
$U=\lfloor T/(2K)\rfloor$. A working scale $Y\in[U,KU]$ then satisfies
$T/(4K)\le Y\le T/2$ for large $T$. This is sufficient for a positive
constant. The proof on paper used the prime number theorem for every
large window. The explicit choice $1/(8\cdot10^9)$ in that argument
is not part of the formal statement.

The formal definitions require a finite set for each admissible pair
$(a,d)$. The condition on its length in \code{rich} is divisibility of
$\omega(n)-1$ in the natural numbers. The proof has $\omega(n)\ge1$,
so there is no ambiguity from truncated subtraction. In the definition
\code{IsWBEP}, Korselt divisibility is taken in the integers at the two
bases $a$ and $-a$. The extra exclusion $n\ne-a$ holds automatically.

\subsection*{What was checked}
The local axiom reports for \code{rich_density} and
\code{many_odd_density} list only \code{propext}, \code{Classical.choice}
and \code{Quot.sound}. An earlier Linux run of Lake Comparator checked
the expanded odd-length statement against a separate specification,
among thirteen targets. That comparison did not separately specify the
full variable-modulus statement. The public verification by
Sutherland~\cite{AVS} covers the imported development.
The numerical constants and intermediate estimates used in this
exposition need not agree with the choices of the Lean proof.

\clearpage
\subsection*{Authorship and method}
Daniele Cappello designed and directed UNICO/NOUS, set the research goals
and coordinated the investigations and checks. OpenAI Codex and
Anthropic Claude Code carried out most of the mathematical development,
Lean formalization, critical checks and writing. The paper draws on
the project's earlier work on the two signs. The author does not claim
to have personally verified the full proof. The checks reported here
are computational and do not constitute independent human peer review.

\end{document}